\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode
\input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Integral Eulerian magnitude homology of paths},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\EMH}{\operatorname{EMH}}
\newcommand{\EMC}{\operatorname{EMC}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}_{\Z}}
\PaperTitle{Integral Eulerian magnitude homology of paths}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{28 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For a unit-edge path, we identify each fixed-frame Eulerian magnitude chain
complex with a signed, degree-reindexed augmented join of discrete occurrence
sets, one set for each vertex absent from the frame. Its integral homology is
free and concentrated in the degree equal to the width of its interval hull.
Consequently translated inclusions of minimal subpaths induce a direct-sum
decomposition of every bigraded homology group. This implies the path-rank
recurrence conjectured by Martin II and Sazdanovi\'c and gives a finite frame
formula and explicit integral bases.
\end{abstract}
\PaperAssuranceStatus{The principal results have candidate status under
AIM-R v2.6 Accepted \cite{aimr}: its established-status threshold has not
been met. The general argument is a written proof supported by participating
AI audits and finite exact checks.}

\section{The path recurrence}
Eulerian magnitude homology, introduced by Giusti and Menara \cite{gm},
uses globally distinct landmark vertices in magnitude chains.
Let $P_n$ be the unit-edge path on $\{0,\ldots,n\}$, with distance
$d(x,y)=|x-y|$. Its integral chain group $\EMC_{k,\ell}(P_n)$ is free on
injective words $x=(x_0,\ldots,x_k)$ satisfying
\[
 |x|=\sum_{i=1}^{k}|x_i-x_{i-1}|=\ell .
\]
The differential is
\[
 \partial x=\sum_{\substack{1\le i\le k-1\\
 |x_{i-1}-x_i|+|x_i-x_{i+1}|=|x_{i-1}-x_{i+1}|}}
 (-1)^i(x_0,\ldots,\widehat{x_i},\ldots,x_k).
 \tag{1}\label{eq:boundary}
\]
Write $\EMH_{k,\ell}$ for its homology. Endpoints are never deleted.
The geodesic walk interpolating a word may revisit vertices; it is the
landmark word that must be injective.

Martin II and Sazdanovi\'c \cite[Conjecture 8.2]{ms} ask whether
$\rk\EMH_{k,\ell}(P_n)=(n-k+1)\rk\EMH_{k,\ell}(P_k)$.
We obtain the following integral form. All homology below uses coefficients
in $\Z$.

\begin{theorem}\label{thm:main}
For $n\ge0$, $0\le k\le n$ and $\ell\ge0$, let
$\iota_a:P_k\longrightarrow P_n$ be $v\mapsto a+v$.
Then the map
\[
 \bigoplus_{a=0}^{n-k}\EMH_{k,\ell}(P_k)
 \ \xrightarrow{\ \sum_a(\iota_a)_*\ }\ \EMH_{k,\ell}(P_n)
 \tag{2}\label{eq:main}
\]
is an isomorphism, and these groups are free abelian.
\end{theorem}

Kaneta and Yoshinaga's framing applies to paths at every length
\cite[Example 2.3(2), Proposition 3.7 and Theorem 3.12]{ky}.
Their interval chain model \cite[Theorem 4.4]{ky} has one simplex for each
monotone leg, allowing repeated labels across legs. The Eulerian restriction
removes copies of mandatory frame labels and permits at most one occurrence
of each remaining spatial label. Its support is therefore a partition-matroid
independence complex: a join of discrete occurrence sets. This small additional
identification, followed by standard augmented-join algebra, is the observation
used here. We give a self-contained argument with explicit signs.

\section{Frames and occurrence joins}
The hull of $x$ is $[\min_i x_i,\max_i x_i]$. A global extremum cannot be
strictly between its neighbors, so every nonzero boundary term has the
same hull. Let $C^{[a,a+d]}_{*,\ell}$ be the subcomplex with that exact hull.
There is a literal chain decomposition
\[
 \EMC_{*,\ell}(P_n)
 =\bigoplus_{d=0}^{n}\ \bigoplus_{a=0}^{n-d} C^{[a,a+d]}_{*,\ell}.
 \tag{3}\label{eq:hulls}
\]
Translation identifies $C^{[a,a+d]}$ with $C^{[0,d]}$.

Interpolate a word by its continuous unit-speed walk on the real line.
Its \emph{frame} consists, in order, of its initial point, strict direction
reversals and terminal point. For a singleton word the frame is that word.
A deleted vertex in \eqref{eq:boundary} is strictly between its neighbors;
deletion removes a subdivision point of a monotone leg and preserves the
entire parametrized walk. It therefore preserves the frame. In particular,
the exact-hull complex splits into fixed-frame subcomplexes $C^f$.

Intrinsically, frames are the injective words whose every interior entry is
a strict turning point: $(f_j-f_{j-1})(f_j-f_{j+1})>0$.
Fix such a frame $f=(f_0,\ldots,f_r)$ with hull $[0,d]$ and length $\ell$. Its $r$ monotone legs are numbered $1,\ldots,r$. For each integer
$q\in\{0,\ldots,d\}$ not among its coordinates, put
\[
 O_q(f)=\{j:q\text{ lies strictly between } f_{j-1}\text{ and }f_j\},
 \qquad m_q(f)=|O_q(f)|.
\]
The continuous frame walk attains both $0$ and $d$, so every such $q$ lies
inside at least one leg and $m_q(f)\ge1$.
Let $D_q(f)$ be the discrete simplicial complex whose vertices are the
eligible occurrences $(q,j)$, $j\in O_q(f)$, and set
\[
 J_f=\mathop{*}_{q\notin f}D_q(f).
 \tag{4}\label{eq:join}
\]
Thus a face chooses at most one eligible occurrence of each missing label.
Include the empty face; the empty join has augmented chain group $\Z$ in
degree $-1$.

\begin{proposition}\label{prop:join}
If a frame has $r$ legs, then
\[
 H_k(C^f)\cong\widetilde H_{k-r-1}(J_f;\Z).
 \tag{5}\label{eq:shift}
\]
The identification is integral and preserves the explicitly specified
differentials under this degree reindexing.
\end{proposition}
\begin{proof}
A refinement of $f$ can use a missing label $q$ at one eligible leg or omit
it. Using it twice violates injectivity. A frame label is already mandatory
and cannot be selected at another crossing. These are the only restrictions:
sort chosen labels within each leg in its traversal direction. The resulting
word is injective, its added points are smooth, and all original reversals
remain reversals. This construction and reading occurrences from a refinement
are inverse bijections.

Order all eligible occurrences by time along the frame walk: first by leg,
then by that leg's direction. For an oriented face $S$, write $x(f,S)$ for
the corresponding word and define
\[
 \Phi_f[S]=(-1)^{\sum_{(q,j)\in S}j}\,x(f,S).
 \tag{6}\label{eq:phi}
\]
If $(q,j)$ has $m$ chosen occurrences before it, starting the count at zero,
its full-word index is $j+m$. Its magnitude deletion sign is $(-1)^{j+m}$,
whereas its simplex deletion sign is $(-1)^m$. Removing it changes the
exponent in \eqref{eq:phi} by $j$, so
$\partial\Phi_f[S]=\Phi_f\partial[S]$ term by term.
Frame coordinates contribute no deletion terms.
A face with $s$ occurrences has augmented degree $s-1$ and word degree
$r+s$, giving \eqref{eq:shift}, including the empty face.
\end{proof}

We recall the standard split-augmentation calculation for a join, a special
case of the chain-complex K\"unneth formula \cite[Theorem 4.3]{ky}.
\begin{lemma}\label{lem:joinhomology}
Let $N=d-r$ be the number of labels absent from $f$. Then
$\widetilde H_i(J_f;\Z)$ vanishes for $i\ne N-1$ and is free of rank
$\prod_{q\notin f}(m_q(f)-1)$ in degree $N-1$.
\end{lemma}
\begin{proof}
For a discrete $m$-point set, choose one vertex $e_0$. Its augmented complex
$\Z^m\longrightarrow\Z$ splits integrally as the kernel
$\Span\{e_j-e_0:j>0\}$ in degree $0$, plus the identity pair
$\Z\{e_0\}\longrightarrow\Z$ in degrees $0,-1$.

For clarity about degrees, put each such augmentation instead in degrees
$1,0$, tensor the $N$ complexes, and then lower total degree by one.
A face selecting $s$ labels has degree $s-1$; the tensor differential is
the augmented join differential in label order. Reordering its selected
vertices into time order supplies the usual permutation sign.
Expanding the integral splittings, every tensor summand containing an
identity pair is contractible: tensor its contraction with the other
factors, with the ordinary graded sign. Only the tensor of all kernels
remains. It lies in degree $N-1$ and has the claimed free rank.
A singleton factor has zero kernel. If $N=0$, the empty tensor is $\Z$
in degree $0$, hence the empty join contributes $\Z$ in degree $-1$.
\end{proof}

\section{Concentration, the recurrence and bases}
Combining Proposition \ref{prop:join} and Lemma \ref{lem:joinhomology},
a fixed frame contributes only in magnitude degree
\[
 (N-1)+(r+1)=N+r=d.
\]
Thus exact-hull homology is concentrated in the hull's width. There are no
chains above degree $d$ in a width-$d$ hull, so $H_d=\ker\partial_d$ is free
as a subgroup of a free chain group. The integral content of the lemma is
vanishing below the top degree, including torsion. Universal coefficients
then give the same ranks over every coefficient field.

\begin{proof}[Proof of Theorem \ref{thm:main}]
Each $\iota_a$ is an injective isometric embedding, so it preserves
injective words, metric lengths and every deletion in \eqref{eq:boundary};
it therefore induces the claimed chain map.
In \eqref{eq:hulls}, only hulls of width $k$ contribute to degree-$k$ homology. There are $n-k+1$ of them. An injective word of $k+1$ vertices in
$P_k$ uses every vertex, so degree-$k$ chains in $P_k$ already have full
hull. Translation identifies their full-hull complex with the corresponding
summand in \eqref{eq:hulls}; consequently the resulting isomorphism is the
actual sum of induced maps \eqref{eq:main}. Freeness follows from the lemma.
For $k=\ell=0$ the summands are the individual vertex generators; for
$k=0,\ell>0$ both sides vanish. Nonintegral $\ell$ gives no chains.
\end{proof}

Let $\mathcal F_{d,\ell}$ consist of the injective frames with hull $[0,d]$
and total variation $\ell$, and define the finite integer
\[
 R_{d,\ell}=\sum_{f\in\mathcal F_{d,\ell}}
                 \prod_{q\notin f}(m_q(f)-1).
 \tag{7}\label{eq:seed}
\]
The empty product is $1$. The singleton frame belongs to
$\mathcal F_{0,0}$ only.

\begin{corollary}\label{cor:formula}
For $0\le k\le n$,
$\EMH_{k,\ell}(P_n)\cong\Z^{(n-k+1)R_{k,\ell}}$.
For each frame, choose a preferred occurrence of every missing label.
The signed images under $\Phi_f$ of join products of
alternative-minus-preferred occurrence differences, followed by interval
translations, form an integral homology basis.
\end{corollary}
\begin{proof}
The kernel bases in Lemma \ref{lem:joinhomology} tensor to a basis.
Here a join product means the multilinear expansion of the occurrence
differences in increasing label order, each term oriented in time order
with its permutation sign. Apply \eqref{eq:phi} to this chain.
Frame and hull direct sums give the assertion.
\end{proof}

\begin{example}\label{ex:cycle}
For $f=(0,4,1)$, the missing labels $2,3$ each have two occurrences and
$\ell=7$. Taking leg $1$ as preferred in both factors gives, up to overall sign,
\[
\begin{split}
 z={}&(0,2,3,4,1)+(0,2,4,3,1)\\
     &-(0,3,4,2,1)-(0,4,3,2,1).
\end{split}
\]
The eight nonzero deletion terms cancel in pairs. This example exercises
both the leg twist and the label-to-time permutation sign. There is no
incoming degree-$5$ chain on the five vertices.
\end{example}

\paragraph{A path-length assertion in prior work.}
For the path $I_N$ on $N$ vertices, \cite[Example 1.12]{cm} asserts that the
largest nonzero length is $N(N-1)/2$. Already on $I_4=P_3$, the word
$(1,3,0,2)$ has length $7$, zero boundary (both interior points are turns),
and no incoming degree-$4$ chain. It represents a nonzero integral class,
so the asserted value $6$ does not hold.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The results concern undirected unit-edge paths and globally injective
landmarks, separately in each metric length. The formula \eqref{eq:seed}
is a finite frame enumeration, not a closed scalar formula or an efficiency
claim. Useful scalar seed formulas remain a separate problem. The argument
uses the linear order of every leg; no tree or general-graph extension is
asserted.

\paragraph{Research standard, status and verification.}
The principal results have candidate status under AIM-R v2.6 Accepted
\cite{aimr}. Their support is the general integral argument above.
Participating AI examinations addressed its frame restriction, signs,
splitting and induced maps. Separately implemented finite checks corroborated the
model and integral inclusion maps through $P_6$; they do not replace the
arbitrary-size proof. The results are not formalized, and no qualified human
examination or mechanical route covering every general argument is recorded.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex systems assisted with the mathematics, computation, writing and
participating adversarial checks. Claude (Anthropic) provided adversarial AI
review of the preceding manuscript; the report records its scope.
Robert Barritz selected the target and
authorized preparation, and retains responsibility for release and corrections.
No human mathematical examination is documented in the preparation record.

\paragraph{Tools and computational resources.}
The supplementary checks use Python 3.10 or later and the standard library,
with exact integer and rational arithmetic. They run in seconds on an ordinary
desktop; no large computation is needed for the proof.

\paragraph{Reproducibility and supporting material.}
The accompanying \nolinkurl{PATH_EULERIAN_V1_SUPPORT_20261028.zip},
Version 1, contains the exact source, claim map, checks and the
\texttt{VERIFICATION\_REPORT.txt} (Version 1).
Its \texttt{README.txt} gives the reproduction entry points and their scope.
The complete mathematical proof is in this article.

\paragraph{Reuse and declarations.}
Original text and original supporting code are offered under CC0 1.0;
cited third-party work retains its own rights.

\paragraph{Corrections.}
Reports identifying the edition and affected statement may be submitted at
\url{https://tally.so/r/XxVr7O}. Released editions will be preserved and
substantive corrections linked to the versions they affect.

\end{document}